\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.04in,top=0.99in,bottom=0.96in,headheight=15pt,headsep=19pt,footskip=30pt]{geometry}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{172F44}
\definecolor{accent}{HTML}{06635D}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Connected bit symmetry characterizes simple Jordan state spaces},
 pdfauthor={Jared Tilton-Linder},pdfsubject={Quantum foundations and convex geometry},
 pdfkeywords={bit symmetry, Jordan algebras, orbitopes, spectrality, quantum reconstruction}]{hyperref}
\titleformat{\section}{\sffamily\Large\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt}{6pt}
\newtheorem*{mainthm}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\lead}[1]{\textbf{#1.}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\kk}{\mathfrak k}
\newcommand{\p}{\mathfrak p}
\newcommand{\al}{\mathfrak a}
\newcommand{\co}{\operatorname{conv}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{22}{25.5}\selectfont\bfseries\color{ink}Connected bit symmetry characterizes\\[2pt]simple Jordan state spaces\par}
\vspace{6pt}
{\large Jared Tilton-Linder\par}
{\small Portland, Oregon, USA \quad $\cdot$ \quad
\href{https://orcid.org/0009-0000-7085-6646}{ORCID 0009-0000-7085-6646}\par}
{\small Preprint v1.0 \quad $\cdot$ \quad 2 January 2027\par}
\end{center}
\begin{abstract}
A classical bit can be encoded in any ordered pair of perfectly distinguishable pure states. We ask which state spaces admit continuous reversible changes between all such encodings. Consider a nonsingleton finite-dimensional compact convex set with all affine binary effects. We prove that it admits a compact connected group of affine automorphisms transitive on these ordered pairs if and only if it is affinely isomorphic to the normalized state space of a simple Euclidean Jordan algebra. The forward implication requires neither a spectral decomposition postulate nor symmetry of longer lists. We study the orbit of differences of distinguishable pure states. Except for a ball, the two endpoints define independent parallel normal fields on this orbit. Rank rigidity and normal transport recover the pure states as an isotropy orbit. Polarity forces a simplex section, from which we construct the Jordan product. The converse follows from the classical transitivity theorem for Jordan frames.
\end{abstract}
\section{The question}
Let $\Omega$ be a nonsingleton compact convex set in a finite-dimensional real affine space. We work in its affine hull. Its extreme points are called \emph{pure states}. A binary effect is an affine map $e:\Omega\to[0,1]$, and we allow every such map. A pure pair $(p,q)$ is \emph{distinguishable} if some effect has $e(p)=1$ and $e(q)=0$. Equivalently, $p$ and $q$ lie on opposite parallel supports of positive width.

We say that $\Omega$ has \emph{connected bit symmetry} if some compact connected subgroup of its affine automorphism group is transitive on the ordered distinguishable pure pairs. We use the usual topology on affine transformations. A path in the acting group moves both letters of the encoding together.

\begin{mainthm}
The following conditions on $\Omega$ are equivalent.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item[$\rm(i)$] $\Omega$ has connected bit symmetry.
\item[$\rm(ii)$] $\Omega$ is affinely isomorphic to the trace-one section of the cone of squares of a finite-dimensional simple Euclidean Jordan algebra.
\end{enumerate}
\end{mainthm}
In particular, each state has a decomposition into pure states that a measurement distinguishes jointly. The affine symmetry group is transitive on ordered lists of jointly distinguishable pure states of every fixed length. The initially specified subgroup need not be the group supplying these further symmetries.

The main implication is $\rm(i)\Rightarrow(ii)$. Its key step is to apply a geometric rank theorem to the differences of the two letters. The known converse can be phrased in terms of precisely the same differences.

\clearpage
\section{Context and the converse}
An ordered \emph{frame} is a list of pure states distinguishable together. This means that there are affine effects $e_i$ summing to one with $e_i(p_j)=\delta_{ij}$. A compact convex set is \emph{spectral} if every state is a convex combination of a frame. It is \emph{strongly symmetric} if any two frames of equal length are related by an affine automorphism.

M\"uller and Ududec \cite[Theorem 1]{MU} proved self-duality from bit symmetry. The regular odd polygons already show that bit symmetry alone allows non-Jordan examples. Barnum and Hilgert \cite[Theorem 3.5]{BH} proved that spectrality and strong symmetry characterize simplices and simple Jordan state spaces. We derive both properties from the two-letter condition with connectedness. We also give a direct construction of the product, independent of their classification.

Kimura and Nuida \cite[Theorem 5]{KN} characterize ellipsoids under a two-state decomposition assumption. Galley and Masanes \cite[Result 12]{GM} use bit symmetry for a prescribed projective pure space and dynamics. Niestegge \cite[Corollary 1]{N} uses spectral and order assumptions and excludes capacity three. The characterization of Barnum, Ududec and van de Wetering \cite[Corollary 45]{BUW} assumes cone homogeneity. Our hypothesis concerns just the normalized base.

\lead{Jordan notation}A Euclidean Jordan algebra $J$ is a real unital commutative algebra with $[L_x,L_{x^2}]=0$, where $L_x y=x\circ y$, and a positive definite inner product making each $L_x$ self-adjoint. Simplicity excludes nonzero proper ideals. We use standard facts from \cite[Chs.~II--IV]{FK}. The trace form is $\ip x y=\operatorname{tr}(x\circ y)$, the cone $J_+$ of squares is self-dual, and the pure states of its trace-one base are the primitive idempotents. A Jordan frame consists of mutually orthogonal primitive idempotents summing to the unit $\mathbf{1}$. The trace is the sum of the spectral coefficients in such a frame.

\lead{Proof of $\rm(ii)\Rightarrow(i)$}We give the binary case of \cite[Lemma 3.3 and Proposition 3.4]{BH}. An effect extends by homogeneity to the cone and by linearity to its span. Affinity ensures additivity on the cone. By self-duality, the extension is represented by $0\le a\le\mathbf{1}$. For $b\ge0$ the linear operator $L_b$ is positive semidefinite since $\ip x{L_bx}=\ip b{x^2}\ge0$. If $a$ separates $p,q$, then
\[
 \ip p{L_{\mathbf{1}-a}p}=0,\qquad \ip q{L_a q}=0 .
\]
Thus $L_a p=p$ and $L_a q=0$. Hence $\ip p q=0$, and $\ip q{L_pq}=0$ gives $p\circ q=0$. Conversely, $p$ itself distinguishes any such pair.

Complete $p,q$ to a Jordan frame by decomposing the complementary idempotent $\mathbf{1}-p-q$ if nonzero. The eigenvalues of $d=p-q$ are $1$ and $-1$ once each, with any remaining eigenvalues zero. For simple $J$, the identity component of its automorphism group is transitive on this spectral set \cite[Proposition 2.2(i)]{GJ}. This group is compact, being closed and orthogonal for the trace form. It preserves the base and carries the ordered endpoints along, since
\[
                     p=(d^2+d)/2,\qquad q=(d^2-d)/2 .
\]
Conjugating the action by the given affine isomorphism proves (i).\hfill$\square$

\clearpage
\section{The centered geometry}
Assume (i) for a group $K$. Every pure point lies on a support, and an opposite face contains a pure point. Thus $K$ is transitive on pure states. As a compact matrix group, $K$ is a Lie group. The pure set is a compact connected orbit. Its Haar mean $\mu$ is interior, since a supporting height attaining its maximum at the mean would be constant on the spanning orbit. Write $B=\Omega-\mu$ in its linear span $V$, and $M=\operatorname{ext} B$. Average an inner product over $K$ and scale it so that $M$ has radius one. Henceforth all points are centered unless stated otherwise.

Let $-\delta=\min_{p,q\in M}\ip p q$. Averaging against any $p\in M$ gives zero, and $\ip p p=1$, so $0<\delta\le1$. For a minimizing pair $(p,q)$ the height $x\mapsto\ip p x$ is maximal at $p$ and minimal at $q$. It distinguishes them after rescaling. By transitivity,
\begin{equation}\label{pair}
  (p,q)\text{ is distinguishable}\quad\Longleftrightarrow\quad\ip p q=-\delta
  \qquad (p,q\in M).
\end{equation}

\lead{Polarity}Here is a short form of the self-duality argument \cite{MU}. Write $B^\circ=\{y:\ip y x\le1\ \forall x\in B\}$. We claim
\begin{equation}\label{polar}
                    B^\circ=-\delta^{-1}B .
\end{equation}
The lower bound on pure overlaps gives $A=-\delta^{-1}B\subseteq B^\circ$. At each $z\in\partial B$ choose a supporting height and a pure minimizer $q$ on its opposite face. In a finite pure decomposition of $z$, every term maximizes the height. Equation \eqref{pair} gives $\ip{-q/\delta}z=1$. Every exterior point is $tz$ for some such $z$ and $t>1$, hence lies outside $A^\circ$. Thus $A^\circ=B$ and bipolarity proves \eqref{polar}.

\begin{lemma}\label{irr}
The real representation of $K$ on $V$ is irreducible.
\end{lemma}
\begin{proof}
Let $P$ project orthogonally onto a nonzero invariant subspace. The vectors $Pp$ for $p\in M$ have the same positive length, since $M$ spans. For fixed $p$ the height $x\mapsto\ip{Pp}{Px}$ is maximal at $p$ and has strictly negative minimum by averaging. A pure minimizer is distinguished from $p$. Equivariance now gives one constant $\beta<0$ for $\ip{Pa}{Pb}$ on all distinguished pairs.

For any $w\ne0$, take $rw\in\partial(B-B)$ with $r>0$. Write $rw=x-y$ with $x,y\in B$. A supporting height there places $x,y$ on opposite faces of $B$. Decompose each into pure points of its face. All cross pairs are distinguished, so $\ip{Px}{Py}=\beta<0$. In particular $Pw\ne0$. Thus $P$ is injective.
\end{proof}

\lead{The ball case}If $\delta=1$, every pure point has its antipode in $M$. Hence $B=B^\circ$, so $B$ lies in the unit ball and by polarity contains it. Connectedness excludes a segment. The ball is the state space of the simple spin factor on $\R\oplus V$, with product $(s,x)\circ(t,y)=(st+\ip x y,sy+tx)$ and trace $2s$, via $x\mapsto(1,x)/2$. Its boundary is a single orbit of the standard isotropy action of a round sphere. We assume $\delta<1$ below.

\clearpage
\section{The orbit of differences}
Take the single $K$-orbit
\[
 D=\{p-q:p,q\in M,\ \ip p q=-\delta\}.
\]
It is a compact connected smooth embedded submanifold, as is $M$, by the compact Lie group orbit theorem. Its squared radius is $2(1+\delta)$. For every nonzero height, a pure maximizer and a pure minimizer on $B$ are distinguished. Equality of support functions gives
\begin{equation}\label{width}
                         \co D=B-B .
\end{equation}
In particular $D$ affinely spans $V$.

\begin{lemma}\label{fields}
For a distinguished pair $(p,q)$ and $c=p-q$, the endpoints are smooth functions of $c$, and
\begin{equation}\label{tangent}
                      T_cD=T_pM+T_qM .
\end{equation}
As vector fields along $D$, the endpoints are independent parallel normal fields.
\end{lemma}
\begin{proof}
The height $\ip c x$ on $M$ is at most $1+\delta$, with equality only at $p$ since $\ip p x\le1$ with equality only there. Likewise $q$ is its unique minimizer. The chord therefore determines the ordered pair. Writing $K_x$ for a stabilizer, we have $K_c=K_p\cap K_q$. The endpoint maps from $K/K_c$ to $K/K_p$ and $K/K_q$ are smooth. Differentiating $c=p-q$ gives the forward inclusion in \eqref{tangent}.

The reverse inclusion is the implication in Gichev \cite[preprint, Eq.~(15)]{G}, applied to $p,-q$ using \eqref{width}. We include the local argument, since these orbits need not be regular. For $v\perp T_cD$ there is $C\ge0$ such that
\[
             \ip v{d-c}\le C\norm{d-c}^2 \qquad(d\in D).
\]
Indeed $D$ near $c$ is a smooth graph over $T_cD$ with vanishing first derivative in the normal direction. Taylor's estimate gives the bound there, and compactness gives it off that neighborhood. Since $\ip c{d-c}=-\norm{d-c}^2/2$, both $c$ and $v+2Cc$ define heights maximized at $c$ on $D$.

By \eqref{width} either direction $u$ satisfies
\[
  \ip u p-\ip u q=\max_{x\in M}\ip u x-\min_{y\in M}\ip u y .
\]
Thus $p$ maximizes and $q$ minimizes each height on $M$. Both directions therefore annihilate $T_pM$ and $T_qM$. Subtracting shows that $v$ does too. Taking orthogonal complements proves \eqref{tangent}.

The vector $p$ is orthogonal to $T_pM$ by constant radius and to $T_qM$ by minimal overlap. The same holds for $q$. By \eqref{tangent} these are normal fields on $D$. Their derivatives lie in $T_pM$ and $T_qM$, respectively, hence in $T_cD$. This is exactly parallelism for the normal connection. The Gram determinant $1-\delta^2$ is positive.
\end{proof}

The point of passing to $D$ is that both endpoints are defined globally there. A pure point alone can have many distinguishable partners.

\clearpage
\section{From the difference orbit to the pure orbit}
We use two results of Olmos \cite[Theorems A and C]{O}. See also Gorodski and Olmos \cite[preprint, Theorems 3.3 and 3.4]{GO}. For a compact, full, homogeneous, extrinsically irreducible Euclidean submanifold of dimension at least two, rank at least two implies that it is an isotropy orbit of a simple symmetric space. Here rank counts independent locally parallel normal fields. Moreover, for a connected compact group acting transitively by ambient isometries, the action of each element on the normal space at a point agrees with parallel transport along some path to its image.

\lead{Checking irreducibility}If $D$ split as an extrinsic product $A_1\times A_2$ in orthogonal affine factors of positive dimensions, write $X\in\operatorname{Lie}K$ in blocks in the two direction spaces. At $(a,b)$ the first component of its velocity lies in $T_a A_1$. Subtract the velocity at $(a,b')$. Then
\[
                 X_{12}(b-b')\in\bigcap_{a\in A_1}T_a A_1=\{0\}.
\]
Indeed the height in the direction of a common tangent vector has a maximum on the compact factor, where that vector must also be normal. Fullness gives $X_{12}=0$ and skew symmetry gives $X_{21}=0$. Connectedness would make both subspaces $K$-invariant, contradicting Lemma~\ref{irr}.

\lead{Checking dimension}The full connected orbit $D$ has positive dimension. If it were a curve, it would be a Riemannian circle. The effective connected transitive group would be a circle of rotations, since any element fixing $D$ pointwise fixes its span. A nontrivial irreducible real representation of a circle is two-dimensional. Thus $M$ would be the entire unit circle, contradicting $\delta<1$.

\lead{Recovering the endpoints}Lemma~\ref{fields} supplies rank at least two. Theorem A gives an isotropy group $H$ with $D=Hc$. We may take the connected compact isotropy image. Indeed, the identity component of a compact Lie group has finite index, so its orbits in $D$ form a finite partition into compact sets. Connectedness leaves just one. The congruence can be centered since a full spherical set has a unique sphere center. Apply Theorem C to $H$ on $D$ (see also \cite[Theorem 5.1(ii) and \S6]{O}). For $h\in H$, parallel transport of the first endpoint along the given path yields
\[
                           p(hc)=h\,p(c).
\]
Thus $M=Hp(c)$, since the first endpoint ranges over $M$. In particular $H$ preserves $B$. No equality between the original and recovered groups is needed.

\lead{A section}Use the noncompact dual symmetric pair $\kk\oplus\p$ and identify $V=\p$. The recovered isotropy representation is irreducible because the symmetric space is simple. Thus its invariant metric is a multiple of the Cartan metric. We recall the standard restricted-root facts \cite{H}. A maximal abelian subspace $\al\subset\p$ meets every orbit in one orbit of the Weyl group $W$. The centralizer in $\p$ of a regular $u\in\al$ is $\al$, and regular elements are dense there. Take $\lambda\in M\cap\al$ dominant, and put $P=\co(W\lambda)$.

\clearpage
\section{Why the section is a simplex}
If $u\in\al$ is regular, any maximizer $y\in M$ of its height satisfies $\ip u{[Z,y]}=0$ for all $Z\in\kk$. Invariance of the Killing form and nondegeneracy on $\kk$ imply $[u,y]=0$, so $y\in W\lambda$. By density and continuity of the support functions, orthogonal projection satisfies
\begin{equation}\label{sect}
       \pi_{\al}B=B\cap\al=P,\qquad P^\circ=B^\circ\cap\al=-\delta^{-1}P ,
\end{equation}
where the first polar is taken in $\al$. In fact projection has the same support function as $P$, and $P\subseteq B\cap\al$. All vertices of $P$ form one orbit, since distinct equal-length orbit points are exposed by their own heights. Duality gives a single orbit of facets as well.

\lead{The diagram}We give the needed special case of the biorbitope argument of Kobert and Scheiderer \cite[Theorem 6.7]{KS}. If $-I\in W$, then $-\lambda\in M$, contrary to $\delta<1$. This excludes rank one. Use the irreducible reduced root system of indivisible restricted roots, with simple roots $\alpha_i$. The support $S$ consists of the nodes with $\ip\lambda{\alpha_i}>0$.

For each leaf $i$ whose deletion leaves a member of $S$, use the dual vector $\omega_i$ with $\ip{\omega_i}{\alpha_j}=\delta_{ij}$. It defines a facet through $\lambda$. Indeed its maximum on $W\lambda$ occurs at $\lambda$. To see this, break ties by a strictly dominant height. Reflecting a point having a negative simple-root pairing improves one of the two heights without decreasing the first, so the winner must be dominant. The reflections at all nodes other than $i$ fix $\omega_i$. Their diagram is connected and they act irreducibly on $\omega_i^\perp$. The projection of $\lambda$ there is nonzero. Its orbit has zero mean and spans that hyperplane, proving the facet assertion.

Distinct such leaves give inequivalent normal rays, since each Weyl orbit has a unique dominant representative. A finite irreducible Dynkin diagram is a tree. Consequently there can be only two leaves, and $S$ must be a singleton at one of them. Among the connected chains, only $A_\ell$ with $\ell\ge2$ lacks $-I$ in its Weyl group (the other types are $B,C,F_4,G_2$, including the $BC$ Weyl group). Thus $W$ permutes $n=\ell+1$ coordinates on their sum-zero subspace. A dominant vector supported at an endpoint has one exceptional coordinate, so $W\lambda$ is precisely the vertex set of a regular simplex.

There are no doubled restricted roots in this case. Otherwise Weyl conjugacy would give $2\alpha_i$ as a root for some simple $\alpha_i$. The Cartan integer of a neighboring simple root against $2\alpha_i$ would be $-1/2$, violating integrality.

\lead{Frames}The barycentric coordinates of $\pi_{\al}x$ are affine effects summing to one. Every state is $H$-conjugate into this simplex. Any pairwise distinguishable pure list lies in a common section, since the same stationarity argument at minimum overlap gives zero bracket for every pair. Every such list sits in a maximal abelian subspace, and these subspaces are conjugate under $H$. Its entries in $\al$ are simplex vertices. Unused barycentric outcomes can be merged into a selected outcome. Section permutations therefore give symmetry of lists of every size. In particular, a pairwise distinguishable pure list is jointly distinguishable. We have proved spectrality and strong symmetry.

Giannelli \cite[Theorem 3.1]{Gi} states that bit symmetry and the no-restriction hypothesis imply simultaneous distinguishability of pairwise distinguishable states. His statement does not require connectedness. Under connected bit symmetry, we prove the pure-state case independently and also derive spectrality and strong symmetry.

\clearpage
\section{The Jordan product}
Spectrality and frame symmetry already give the result by \cite[Theorem 3.5]{BH}, since a nonsingleton simplex has disconnected pure set. For completeness, we reconstruct the product directly from the section.

Adjoin the mass coordinate, writing $E=\R\oplus V$, with $H$ fixing the first summand. Write $e_i=(1,\lambda_i)$ for the lifted simplex vertices. Choose the inner product
\[
 \ip{(s,x)}{(t,y)}_E=(st+(n-1)\ip{x}y)/n .
\]
The $e_i$ form an orthonormal basis of $\Sigma=\R\oplus\al$, since the centered vertices have unit length and off-diagonal overlap $-1/(n-1)$. For $x=\sum x_i e_i$ the mass is $\sum x_i$.

The fixed mass line enlarges the section to $\Sigma$ without changing its Weyl group. By Chevalley restriction for connected polar representations \cite[Theorem 1.4.4]{Go}, the Weyl-invariant cubic $\sum x_i^3$ on $\Sigma$ extends to an $H$-invariant homogeneous cubic $f$ on $E$. Restriction preserves degree. At a regular diagonal point its gradient is perpendicular to the orbit, hence in $\Sigma$. Therefore $Q=\nabla f/3$ satisfies $Q(x)=\sum x_i^2e_i$ on $\Sigma$ by continuity. Polarizing $Q$ gives a commutative bilinear product with $x^2=Q(x)$ and self-adjoint $L_x=\tfrac16\operatorname{Hess}_x f$.

Label the vertices by their exceptional coordinates, so $\lambda_i=a(\epsilon_i-\mathbf1/n)$ with fixed $a\ne0$ in standard type $A$ coordinates. Thus each root on a diagonal $x$ is proportional to $x_i-x_j$. Set $[Z,(s,y)]=(0,[Z,y])$. For the root pair $\pm\alpha_{ij}$, let $\kk_{ij}$ and $\p_{ij}$ be the compact and tangent parts of its two root spaces together. Then
\[
 E=\Sigma\oplus\bigoplus_{i<j}\p_{ij},\qquad [Z,x]=(x_i-x_j)A_{ij}Z\quad(Z\in\kk_{ij})
\]
with a fixed isomorphism $A_{ij}:\kk_{ij}\to\p_{ij}$. Indeed, writing $Z=Y+\theta Y$ with $Y$ a root vector and $\theta$ the Cartan involution gives $[Z,x]=-\alpha_{ij}(x)(Y-\theta Y)$. Differentiating equivariance gives
\[
                   2L_x[Z,x]=[Z,Q(x)] .
\]
Thus $L_x$ acts on $\p_{ij}$ by $(x_i+x_j)/2$, first for distinct coordinates and then by continuity. On $\Sigma$ it acts coordinatewise. Hence $[L_x,L_{x^2}]=0$ and $\sum e_i$ is a unit, by diagonalization. The cone of squares consists exactly of the conjugates of nonnegative diagonals, which by \eqref{sect} form the cone over $B$. Each $e_i$ is primitive since it generates an extreme ray. The spectral trace is thus mass. A proper nonzero ideal would have an orthogonal complementary ideal by self-adjointness, so each pure point would belong to just one of the two summands. The two nonempty closed parts would disconnect the pure orbit. Thus the algebra is simple.\hfill\mbox{$\square$}

\lead{Changing relative masses}If $\Omega$ is the unit-mass base of a cone, the affine isomorphism extends by scaling to a linear order isomorphism on its span, taking mass to Jordan trace. In a Jordan frame choose $b=2e_1+\sum_{i>1}e_i$. The quadratic representation $2L_b^2-L_{b^2}$ is a cone automorphism \cite{FK}. It scales $e_1$ by four and fixes $e_2$. This supplies a mathematical order automorphism. Physical implementation would require a separate argument.

\clearpage
\setlength{\parskip}{4pt}
\section{Scope and boundary cases}
\lead{Connectedness matters}Consider the regular pentagon, an odd-polygon example from \cite{MU}. Its dihedral group is transitive on ordered distinguishable vertex pairs. At a vertex of argument $0^\circ$, supporting normals range from $-36^\circ$ to $36^\circ$. The possible opposite vertices are exactly those at $144^\circ$ and $216^\circ$. Rotations move the first vertex and a reflection exchanges the partners. The pentagon cannot be a Jordan state space. A Jordan state space with finitely many pure points is a simplex, by the spectral theorem and the simple-factor classification \cite{FK}.

\lead{Farthest pairs}Write $(x,y)$ for a point in the product of two unit disks. The Euclidean diameter $2\sqrt{2}$ requires antipodes in both disks. Independent rotations act transitively on the ordered pairs $((u,v),(-u,-v))$ for unit $u,v$. Yet the effect $(1+\ip u x)/2$ also distinguishes $(u,v)$ from $(-u,v)$. Their midpoint $(0,v)$ differs from the center, which every affine automorphism fixes. Thus transitivity on farthest pairs alone does not imply bit symmetry.

\lead{Effect availability}Restrict the effects on this product to the convex hull of $0,1$ and $(2+\ip u x+\ip v y)/4$ for unit $u,v$. Reversing one direction at a time shows that these effects separate states. Each displayed nonconstant effect distinguishes only $((u,v),(-u,-v))$. A convex combination attaining both extremes must do so in every term of positive weight. Thus only the farthest pairs remain distinguishable. The product is centrally symmetric with boundary segments. A simple Jordan base of rank two is a ball. In rank $r>2$ reflection of a frame vertex about the invariant center $\mathbf{1}/r$ gives a negative coordinate.

\lead{Scope}For a single system the possibilities include real, complex and quaternionic matrix state spaces, the exceptional Albert algebra state space, and balls of dimension at least two. The theorem specifies no composition rule, instrument or recovery procedure and does not select the complex field.

\lead{Consequences for mixtures}The ability to change the encoding of a single bit constrains mixtures at every frame length up to the capacity of the system. The proof explains how this happens. Every linear reading achieves its full range on a pair. Transitivity collects the oriented differences of these pairs into one smooth orbit. Outside the ball case the two independent parallel endpoint fields allow rank rigidity to recover the symmetries of longer frames.

\section*{Verification and methodology}
\lead{Formal verification}The accompanying Lean 4 module \texttt{ConnectedBitSymmetry.lean} checks parts of Lemmas~\ref{irr} and \ref{fields}. The statement \texttt{projection\_test} uses the opposite-face representation of directions. The statement \texttt{rank\_witness} assumes the centered compact unit pure set, isometric pair transports, a nondegenerate pair, differentiable endpoint selectors along curves and the quadratic normal estimate. It proves the normality, parallelism in terms of curve velocities, and pointwise independence of the endpoint fields. The geometric construction of these inputs, the rigidity and classification arguments, and the converse are outside the formalization.

\lead{Use of AI}OpenAI's ChatGPT and Codex were used extensively to explore conjectures, develop proofs, search the literature, draft and revise the text, run adversarial checks, and produce Lean and Python code. Anthropic's Claude was used for an additional critique and suggested making the converse explicit. These checks do not constitute independent human peer review.

\clearpage
\begingroup
\setlength{\parskip}{0pt}

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{6pt}
\bibitem{MU} M. P. M\"uller and C. Ududec.
Structure of reversible computation determines the self-duality of quantum theory.
\doi{10.1103/PhysRevLett.108.130401}{Phys. Rev. Lett. \textbf{108}, 130401 (2012)}. \arx{1110.3516}.
\bibitem{BH} H. Barnum and J. Hilgert.
Spectral properties of convex bodies.
\doi{10.5802/jolt.1118}{J. Lie Theory \textbf{30}, 315--344 (2020)}.
An expanded account is \emph{Strongly symmetric spectral convex bodies are Jordan algebra state spaces}, \arx{1904.03753}. We use the numbering of the journal article.
\bibitem{KN} G. Kimura and K. Nuida.
On affine maps on non-compact convex sets and some characterizations of finite-dimensional solid ellipsoids.
\doi{10.1016/j.geomphys.2014.06.004}{J. Geom. Phys. \textbf{86}, 1--18 (2014)}. \arx{1012.5350}.
\bibitem{GM} T. D. Galley and L. Masanes.
Classification of all alternatives to the Born rule in terms of informational properties.
\doi{10.22331/q-2017-07-14-15}{Quantum \textbf{1}, 15 (2017)}. \arx{1610.04859}.
\bibitem{N} G. Niestegge.
Continuous symmetry entails the Jordan algebra structure of finite-dimensional quantum theory.
\arx{2411.19672v3} (2025).
\bibitem{BUW} H. Barnum, C. Ududec and J. van de Wetering.
Self-duality and Jordan structure of quantum theory follow from homogeneity and pure transitivity.
\arx{2306.00362v2} (2026).
\bibitem{FK} J. Faraut and A. Kor\'anyi.
\doi{10.1093/oso/9780198534778.001.0001}{\emph{Analysis on Symmetric Cones}}.
Oxford University Press, Oxford (1994).
\bibitem{GJ} M. S. Gowda and J. Jeong.
On the connectedness of spectral sets and irreducibility of spectral cones in Euclidean Jordan algebras.
\doi{10.1016/j.laa.2018.09.006}{Linear Algebra Appl. \textbf{559}, 181--193 (2018)}. \arx{1805.01744}.
\bibitem{G} V. M. Gichev.
Polar representations of compact groups and convex hulls of their orbits.
\doi{10.1016/j.difgeo.2010.05.005}{Differential Geom. Appl. \textbf{28}, 608--614 (2010)}. \arx{0909.0379v1}, p.~9.
\bibitem{O} C. Olmos.
Homogeneous submanifolds of higher rank and parallel mean curvature.
\doi{10.4310/jdg/1214455074}{J. Differential Geom. \textbf{39}, 605--627 (1994)}. See pp.~606--607 and 620--621.
\bibitem{GO} C. Gorodski and C. Olmos.
Almost symmetric submanifolds.
\doi{10.1112/jlms.70747}{J. Lond. Math. Soc. \textbf{114}, no.~5, e70747 (2026)}. \arx{2509.23301v2}.
\bibitem{H} S. Helgason.
\doi{10.1090/gsm/034}{\emph{Differential Geometry, Lie Groups, and Symmetric Spaces}}.
Graduate Studies in Mathematics \textbf{34}, American Mathematical Society, Providence (2001), Chs.~VI--VII and X.
\bibitem{KS} T. Kobert and C. Scheiderer.
Spectrahedral representation of polar orbitopes.
\doi{10.1007/s00229-021-01337-z}{Manuscripta Math. \textbf{169}, 185--208 (2022)}. \arx{2010.02045}.
\bibitem{Gi} L. Giannelli.
\href{https://hdl.handle.net/10722/373252}{\emph{Dynamics in operational probabilistic theories}}.
PhD thesis, University of Hong Kong (2025). See \S3.4, Theorem~3.1, p.~55.
\bibitem{Go} C. Gorodski.
\href{https://math.osu.edu/sites/default/files/A\%20Metric\%20Approach\%20to\%20Representations\%20of\%20Compact\%20Lie\%20Groups.pdf}{\emph{A metric approach to representations of compact Lie groups}}.
Lecture notes (2014), Theorem 1.4.4.
\end{thebibliography}
\end{document}